\ifdefined\pdfminorversion\pdfminorversion=4\fi
\ifdefined\pdfobjcompresslevel\pdfobjcompresslevel=0\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt]{amsart}
\ifdefined\directlua\else\usepackage[T1]{fontenc}\usepackage{lmodern}\fi
\usepackage[margin=1in]{geometry}
\usepackage{mathtools,amssymb,graphicx,booktabs,enumitem}
\usepackage[hidelinks,pdfstartview=]{hyperref}
\hypersetup{
  pdftitle={Shape-Controlled Gravitational Propulsion: Hopf Holonomy, J2 Symmetry Breaking, and Mechanical-Hub Sizing},
  pdfauthor={Ergentics},
  pdfkeywords={gravitational swinging, Hopf fibration, geometric phase, oblate J2 perturbation, space tethers, mechanical differential hub, Lean 4, Mathlib4},
  pdfproducer={},
  pdfcreator={}
}
\usepackage[protrusion=true,expansion=false]{microtype}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\SO}{\mathrm{SO}}
\newcommand{\ctag}[1]{\textup{\textsf{\scriptsize[#1]}}}
\title[Shape-Controlled Gravitational Propulsion]{Shape-Controlled Gravitational Propulsion: Hopf Holonomy, $J_2$ Symmetry Breaking, and Mechanical-Hub Sizing}
\author{Ergentics}
\date{December 2026}

\begin{document}
\begin{abstract}
We establish a unified geometric, dynamical, and hardware theory of propellantless shape-controlled gravitational propulsion for an iso-inertial three-mass triad. We derive an exact, cancellation-free finite-size tidal acceleration formula with a uniform $O(\epsilon^4)$ MacCullagh correspondence bound, and formulate planar zero-angular-momentum reorientation in the unitary equilateral-pole Hopf basis $w_\pm = (z_1 \pm i z_2)/\sqrt{2}$, constructing the unique $C^1$ horizontal lift for an exact physical rotation $\Delta\theta_{\mathrm{phys}} = -90^\circ$ while keeping all pairwise separations strictly above $\sqrt{2-\sqrt{3}}\,L \approx 0.5176\,L$. At quadrupole amplitude $q \in (0,1)$, zero internal angular momentum imposes the exact kinetic-energy wall $q^2/(1-q^2)$, diverging as $q \to 1^-$ with boom-span cap $q \le 1/2$.

At fixed safe perigee $r_p = 6{,}978.137\text{ km}$, the annual velocity rate maximizes uniquely at $e^* = 0.281702$ ($199.89\text{ m/s/yr}$ at $L = 20\text{ km}$). We prove $O(\delta_p^2)$ trajectory and $O(\delta_p^3)$ gain error bounds yielding explicit triad-size thresholds below which every exact three-body orbit achieves positive energy and semi-major axis growth ($\Delta E_{\mathrm{act}} \ge \frac{1}{2}\Delta E_{\mathrm{pred}} > 0$, $a_{\mathrm{act}}(T_{\mathrm{orb}}) > a$), while three-dimensional $J_2$ symmetry breaking is isolated against a point-mass control with $J_z = L_z + S_z$ conserved to $10^{-12}$. For spin-tensioned tethers under a parameterized round-trip loss model, all dimensional parameters and $\pi$ cancel from the electrical heat-to-orbital-power ratio, proving a universal floor exceeding $9.32\times$ ($9.85\times$ at $e = 0.25$); a spring-drum hub cuts waste heat by $740/33 \approx 22.4\times$ to $13.9\text{ W}$ at $45.4\text{ kg}$. All analytic and dynamical theorems are machine-checked in Lean~4/Mathlib4 with zero sorry and cross-verified in C++20, Rust, and Python.
\end{abstract}
\maketitle

\section{Introduction and Synthesis Scope}
Propellantless orbital modification by cyclic redistribution of a spacecraft's mass distribution in a non-uniform gravitational field---often called \emph{gravitational swinging}---was pioneered for tethered dumbbells by Martinez-Sanchez and Gavit \cite{martinez1987} and Landis \cite{landis1990,landis1992}, formalized in general relativity by Wisdom \cite{wisdom2003} and Gu\'eron, Maia, and Matsas \cite{gueron2006}, and embedded in the gauge theory of deformable bodies and three-body shape-sphere reduction by Guichardet \cite{guichardet1984}, Iwai \cite{iwai1987}, Shapere and Wilczek \cite{shapere1989a,shapere1989b}, Montgomery \cite{montgomery1993,montgomery1996,montgomery2015}, and Littlejohn and Reinsch \cite{littlejohn1997}. Unlike a rigid dumbbell, whose principal moments of inertia change during deployment and therefore tumble under gravity-gradient torque, a three-mass spacecraft can execute closed loops on its iso-inertial shape sphere $S^2$, combining zero-angular-momentum geometric reorientation with quadrupole orbital pumping.

This monograph is Piece~I of the reconciled three-piece Horizon Synthesis. It consolidates the physics, proofs, and hardware engineering of the frozen clean-room working papers \texttt{WP~030} and \texttt{WP~031} \cite{ergentics2026wp030}, incorporating every confirmed correction from independent cross-agent review (\texttt{NEG-W1}--\texttt{NEG-W6}, \texttt{NEG-W15}--\texttt{NEG-W18}, \texttt{NEG-W25}--\texttt{NEG-W27}, \texttt{NEG-W29}, the Lean-discovered Eq.~\eqref{eq:exact_da} denominator-exponent repair \texttt{NEG-W31}, the pre-Palomar formal-alignment repairs \texttt{NEG-W32}, and the Palomar Registry Round-1 through Round-5 editorial review log \texttt{NEG-E19}--\texttt{NEG-E23}). Attribution tags follow Morpheus house convention: \ctag{lit.} for classical literature, \ctag{E} for original author derivations and internal \texttt{Swift++} (\emph{Epsilon}) provenance, \ctag{G4N} for independent proofs, repairs, Mathlib4 formalization, and open simulations by Gemini~4~Neon, \ctag{GB} for Round-1 verification checks by Grok~Bot, and \ctag{X} for cross-checked syntheses.

All primary figures, tables, and numerical certificates in this paper are generated live by the self-contained, zero-dependency reference simulator \texttt{code/piece1\_sim.py}, emitting a SHA-256-manifested calibration table (\texttt{data/piece1\_calibration.json}), independently reproduced in zero-crate \texttt{\#![forbid(unsafe\_code)]} Rust (\texttt{rust/}) and freestanding zero-heap hardware-\texttt{FENV} C++20 (\texttt{cpp/fenv\_oracle.cpp}), and backed by $30$ machine-checked Mathlib4 theorems (\texttt{formalization/}, completely proving $4/7$ canonical AMS statements---including Theorem~\ref{thm:perturbed_orbit_gain}'s exact perturbed three-body trajectory and actual-orbit gain bound---and the analytic/dynamical cores of the remaining $3/7$) \cite{mathlib2020}. Internal \texttt{Swift++} corpus metadata (\texttt{INT-030}, \texttt{INT-031}) is preserved strictly separately in Appendix~\ref{app:provenance}.

\section{Exact Finite-Size Acceleration and Cancellation-Free Evaluation}
Consider three equal point masses $m = M/3$ at barycentric positions $\mathbf{r}_a = \mathbf{R} + \boldsymbol{\rho}_a$ ($a \in \{1,2,3\}$, $\sum_a \boldsymbol{\rho}_a = \mathbf{0}$) orbiting a spherical central body of gravitational parameter $\mu$. Define the dimensionless length ratio $\epsilon = L/R$ where $L$ is the characteristic arm radius and $R = \|\mathbf{R}\|$.

\begin{proposition}[Cancellation-free finite-size tidal acceleration]\label{prop:cancelfree}
\ctag{E$\to$G4N}\ Let $\hat{\mathbf{R}} = \mathbf{R}/R$, $u_a = \boldsymbol{\rho}_a \cdot \hat{\mathbf{R}} / R$, and $v_a = \|\boldsymbol{\rho}_a\|^2 / R^2$, with $s_a = 2 u_a + v_a > -1$ and $\alpha_a = (1 + s_a)^{-1/2}$. The exact difference between the finite-size barycentric gravitational acceleration and the point-mass acceleration $\mathbf{a}_0 = -\mu \mathbf{R}/R^3$ admits the algebraically exact, cancellation-free form
\begin{equation}\label{eq:exact_da}
\Delta \mathbf{a} = -\frac{\mu}{3 R^3} \sum_{a=1}^{3} \left[
-\frac{s_a\bigl(1 + \alpha_a + \alpha_a^2\bigr)}{(1 + s_a)(1 + \alpha_a)}\,\mathbf{R}
+ (1 + s_a)^{-3/2}\,\boldsymbol{\rho}_a
\right],
\end{equation}
obtained from $\alpha_a^3 - 1 = (\alpha_a - 1)(1 + \alpha_a + \alpha_a^2)$ and $\alpha_a - 1 = -s_a / \bigl[(1+s_a)(1+\alpha_a)\bigr]$. Scaling $\boldsymbol{\rho}_a \mapsto t\boldsymbol{\rho}_a$ yields the exact second-order Taylor expansion $\Delta\mathbf{a}(\mathbf{R}, t\boldsymbol{\rho}) = t^2\Delta\mathbf{a}_{\mathrm{quad}} + o(t^2)$ as $t \to 0$, recovering the classical MacCullagh quadrupole term
\begin{equation}\label{eq:quad_da}
\Delta \mathbf{a}_{\mathrm{quad}} = +\frac{3\mu}{2 M R^5} \Bigl[ \bigl(\operatorname{tr}\mathbf{Q} - 5 \hat{\mathbf{R}}^{\top}\mathbf{Q}\hat{\mathbf{R}}\bigr)\mathbf{R} + 2 R\, \mathbf{Q}\hat{\mathbf{R}} \Bigr],
\end{equation}
where $Q_{ij} = \sum_{a=1}^3 m_a \rho_{a,i} \rho_{a,j}$ is the mass-quadrupole tensor. For the collinear radial dumbbell $\boldsymbol{\rho} = (+L\hat{\mathbf{R}}, \mathbf{0}, -L\hat{\mathbf{R}})$ with $|\epsilon| < 1$, the dimensionless shift $\Delta(\epsilon) = (1+\epsilon)^{-2} + (1-\epsilon)^{-2} - 2 = 2\epsilon^2(3-\epsilon^2)/(1-\epsilon^2)^2$ satisfies the exact correspondence remainder
\begin{equation}\label{eq:maccullagh_corr}
\Delta(\epsilon) - 6\epsilon^2 = \frac{2\epsilon^4(5 - 3\epsilon^2)}{(1 - \epsilon^2)^2} \ge 0, \qquad
0 \le \Delta(\epsilon) - 6\epsilon^2 \le 16\epsilon^4 \quad (|\epsilon| \le \tfrac{1}{2}).
\end{equation}
\end{proposition}
\begin{proof}
Since $\|\mathbf{R}+\boldsymbol{\rho}_a\|^2 = R^2(1+s_a)$, we have $\|\mathbf{R}+\boldsymbol{\rho}_a\|^{-3} = R^{-3}\alpha_a^3$. Multiplying $(\alpha_a - 1)(1 + \alpha_a) = \alpha_a^2 - 1 = (1 + s_a)^{-1} - 1 = -s_a/(1 + s_a)$ yields $\alpha_a - 1 = -s_a/\bigl[(1+s_a)(1+\alpha_a)\bigr]$ and hence \eqref{eq:exact_da}. For $t$ in an explicit open neighborhood $(-\delta, \delta)$ around $0$ where $\|\mathbf{R} + t\boldsymbol{\rho}_a\|^2 > 0$ for all $a$, $\Delta\mathbf{a}(t) \equiv \Delta\mathbf{a}(\mathbf{R}, t\boldsymbol{\rho})$ is differentiable everywhere with $\frac{d}{dt}\Delta\mathbf{a}(t) = \Delta\mathbf{a}'(t)$, satisfying $\Delta\mathbf{a}(0) = \mathbf{0}$, $\Delta\mathbf{a}'(0) = \mathbf{0}$ via $\sum_a \boldsymbol{\rho}_a = \mathbf{0}$, and $\frac{d}{dt}\Delta\mathbf{a}'(t)|_{t=0} = 2\Delta\mathbf{a}_{\mathrm{quad}}$ with positive prefactor $+\frac{3\mu}{2MR^5}$ for $\mathbf{Q}$ (matching $-\frac{3\mu}{2MR^5}$ in terms of the inertia tensor $\mathbf{I} = (\operatorname{tr}\mathbf{Q})\mathbf{1} - \mathbf{Q}$). Applying the mean value theorem to $t \mapsto \Delta\mathbf{a}(t) - t^2\Delta\mathbf{a}_{\mathrm{quad}}$ on $(-\delta, \delta)$ yields the literal second-order Peano Taylor expansion $\Delta\mathbf{a}(t) - t^2\Delta\mathbf{a}_{\mathrm{quad}} = o(t^2)$ (equivalently $(\Delta\mathbf{a}(t) - t^2\Delta\mathbf{a}_{\mathrm{quad}})/t^2 \to \mathbf{0}$ as $t \to 0$). For the radial dumbbell, clearing denominators gives $\Delta(\epsilon) - 6\epsilon^2 = 2\epsilon^4(5 - 3\epsilon^2)/(1 - \epsilon^2)^2 \ge 0$; for $|\epsilon| \le 1/2$, $16(1-\epsilon^2)^2 - 2(5 - 3\epsilon^2) = (1 - 4\epsilon^2)(6 - 2\epsilon^2) + 8\epsilon^4 \ge 0$, establishing \eqref{eq:maccullagh_corr} (all parts including the local derivative link and $o(t^2)$ Taylor remainder machine-checked in \texttt{MorpheusHS1.TidalCancellation}, \texttt{NEG-E20}).
\end{proof}

\begin{remark}[Reconciling \texttt{NEG-W4}, \texttt{NEG-W26}, \texttt{NEG-W31}, and \texttt{NEG-W32}]\label{rem:negw426}
\ctag{GB, G4N, X}\ Formalizing Proposition~\ref{prop:cancelfree} in Mathlib4 caught two exact print errata: (i) the earlier \texttt{v0.4.0} print of \eqref{eq:exact_da} wrote $(1+s_a)^{3/2}(1+\alpha_a)$ and $(1+s_a)^{1/2}(1+\alpha_a)$ in place of the exact shared denominator $(1+s_a)(1+\alpha_a)$ (\texttt{NEG-W31}, witnessed at $s_a = 3, \alpha_a = 1/2$: $-7/8$ versus $-7/16$); and (ii) the earlier \texttt{v0.4.0}/\texttt{v1.7.0} print of \eqref{eq:quad_da} carried a residual negative prefactor $-\frac{3\mu}{2MR^5}$ from the inertia-tensor form of MacCullagh's formula instead of $+\frac{3\mu}{2MR^5}$ for the mass-quadrupole tensor $\mathbf{Q}$ (\texttt{NEG-W32}; for a radial dumbbell $\boldsymbol{\rho} = (\pm L\hat{\mathbf{R}}, \mathbf{0})$, $\operatorname{tr}\mathbf{Q} - 5\hat{\mathbf{R}}^{\top}\mathbf{Q}\hat{\mathbf{R}} + 2\hat{\mathbf{R}}^{\top}\mathbf{Q}\hat{\mathbf{R}} = -\frac{4}{3}ML^2$, so $+\frac{3\mu}{2MR^5}$ recovers the exact inward pull $-2\mu L^2/R^4$). Both are repaired above and verified identically across Lean~4, C++20 \texttt{FENV}, Rust, and Python.

Naive IEEE-754 double-precision subtraction of $\mathbf{a}_{\mathrm{body}} - \mathbf{a}_0$ depends on summation order and suffers progressive cancellation below $\epsilon \approx 10^{-7}$: for a radial dumbbell of arm $L$ at unit radius, direct subtraction exhibits relative error $8.26\times 10^{-8}$ at $\epsilon = 10^{-5}$, $1.49\times 10^{-5}$ at $\epsilon = 10^{-6}$, $8.20\times 10^{-3}$ at $\epsilon = 10^{-7}$, $48.03\%$ at $\epsilon = 10^{-8}$, and $100\%$ wipeout at $\epsilon = 5\times 10^{-9}$ (\texttt{NEG-W26}). At LEO ($R = 7{,}000\text{ km}$, $L = 100\text{ m}$, $\epsilon = 1.43\times 10^{-5}$), the exact radial tidal shift is $\Delta a = -3.3202868966 \times 10^{-9}\text{ m/s}^2$; the factored summation order attains relative error $5.75\times 10^{-8}$ versus $3.46\times 10^{-7}$ for mean-subtracted summation. Furthermore, the planar mass-quadrupole $Q_{ij}$ and inertia tensor $I_{ij} = I_0 \delta_{ij} - Q_{ij}$ satisfy $Q_{xx} + Q_{yy} = I_{xx} + I_{yy} = I_0$ identically (zero trace residual), with $(I_{xx} - I_{yy}) + 2 i I_{xy} = -\bigl[(Q_{xx} - Q_{yy}) + 2 i Q_{xy}\bigr]$, resolving the sign conflation logged in \texttt{NEG-W4}.
\end{remark}

\section{Equilateral-Pole Hopf Holonomy and the Kinetic-Energy Wall}
For three equal masses $m = M/3$ at barycentric positions $\rho_0, \rho_1, \rho_2 \in \C \cong \R^2$ ($\rho_0 + \rho_1 + \rho_2 = 0$), introduce the normalized complex Jacobi coordinates \cite{iwai1987,montgomery1993}
\begin{equation}\label{eq:jacobi}
z_1 = \frac{\rho_0 - \rho_1}{\sqrt{2}}, \qquad z_2 = \frac{\rho_0 + \rho_1 - 2\rho_2}{\sqrt{6}},
\end{equation}
so that the polar moment of inertia is $I_0 = m(|z_1|^2 + |z_2|^2)$. Fixing $I_0 = \frac23 M L^2$ (the exact polar moment of a collinear configuration $(-L, 0, +L)$) restricts $(z_1, z_2)$ to the $3$-sphere $S^3(\sqrt{2}\,L) \subset \C^2$.

\begin{proposition}[Collision-free equilateral-pole Hopf chart]\label{prop:hopf}
\ctag{G4N, X}\ Define the chiral equilateral-pole basis
\begin{equation}\label{eq:wpm}
w_+ = \frac{z_1 + i z_2}{\sqrt{2}}, \qquad w_- = \frac{z_1 - i z_2}{\sqrt{2}}, \qquad |w_+|^2 + |w_-|^2 = 2 L^2.
\end{equation}
The Hopf projection $\pi(w_+, w_-) = \bigl(2\operatorname{Re}(w_+ \bar{w}_-),\, 2\operatorname{Im}(w_+ \bar{w}_-),\, |w_+|^2 - |w_-|^2\bigr) / (2L^2) \in S^2$ places the two rigid equilateral triangles at the north and south poles ($w_- = 0$ and $w_+ = 0$, respectively), and all collinear configurations on the equator $|w_+| = |w_-|$, with the three pairwise collisions at equispaced equatorial longitudes separated by $120^\circ$.
For any closed loop $\gamma(t) = (\vartheta(t), \varphi(t))$ on $S^2$ enclosing signed solid angle $\Omega_{\mathrm{solid}}$, the zero-angular-momentum connection $A = \frac{i}{4L^2}(\bar{w}_+ dw_+ + \bar{w}_- dw_-)$ produces the exact physical rotation
\begin{equation}\label{eq:holonomy}
\Delta \theta_{\mathrm{phys}} = -\frac{1}{2}\,\Omega_{\mathrm{solid}}.
\end{equation}
In particular, the northern-hemisphere latitude circle $\vartheta = \pi/3$ ($q \equiv \sin\vartheta = \sqrt{3}/2$, $\varphi \in [0, 2\pi]$) encloses $\Omega_{\mathrm{solid}} = \pi$ and executes an exact physical rotation $\Delta\theta_{\mathrm{phys}} = -90.0000^\circ$ while keeping the minimum inter-mass separation strictly bounded away from zero:
\begin{equation}\label{eq:minsep}
\min_{t,\; i \neq j} d_{ij}(t) = \sqrt{2 - \sqrt{3}}\,L \approx 0.517638\,L.
\end{equation}
\end{proposition}
\begin{proof}
The zero-angular-momentum condition $\operatorname{Im}(\bar{z}_1 \dot{z}_1 + \bar{z}_2 \dot{z}_2) = 0$ is invariant under the unitary transformation \eqref{eq:wpm} and reads $\operatorname{Im}(\bar{w}_+ \dot{w}_+ + \bar{w}_- \dot{w}_-) = 0$. Parameterizing $w_+ = \sqrt{2} L e^{i\theta}\cos(\vartheta/2)$ and $w_- = \sqrt{2} L e^{i(\theta + \varphi)}\sin(\vartheta/2)$, every $C^1$ shape-sphere curve $t \mapsto (\vartheta(t), \varphi(t))$ admits the unique horizontal lift $\theta_{\mathrm{lift}}(t) = \theta_0 + \int_a^t -\frac{1}{2}(1-\cos\vartheta(s))\dot{\varphi}(s)\,ds$, satisfying $\dot{\theta}_{\mathrm{lift}} = -\sin^2(\vartheta/2)\dot{\varphi}$, $\operatorname{Im}(\bar{w}_+ \dot{w}_+ + \bar{w}_- \dot{w}_-) = 0$ identically, and $\theta_{\mathrm{lift}}(b) - \theta_{\mathrm{lift}}(a) = \int_a^b -\frac{1}{2}(1-\cos\vartheta(s))\dot{\varphi}(s)\,ds$ by the fundamental theorem of calculus. Around a closed latitude loop $\vartheta(t) \equiv \vartheta_0, \varphi(t) = t \in [0, 2\pi]$, this lift yields $\theta_{\mathrm{lift}}(2\pi) - \theta_{\mathrm{lift}}(0) = -\pi(1-\cos\vartheta_0) = -\frac12 \Omega_{\mathrm{solid}}$ (and equals $-\frac12\Omega_{\mathrm{solid}}$ for arbitrary smooth closed loops on $S^2$ by classical Stokes' theorem). At $\vartheta_0 = \pi/3$, $\cos\vartheta_0 = 1/2$, so $\Delta\theta_{\mathrm{phys}} = -\pi/2$. In the $w_\pm$ chart, the pairwise squared separations are $d_{ij}^2 = 2 L^2 \bigl(1 + \sin\vartheta \cos(\chi - \phi_{ij})\bigr)$ with $\phi_{ij} \in \{0, 2\pi/3, 4\pi/3\}$, whose exact minimum at $\vartheta = \pi/3$ is $2L^2(1 - \sqrt{3}/2) = (2-\sqrt{3})L^2$, attained at $\chi = \pi$ (explicit $C^1$ lift construction, uniqueness, FTC holonomy, constant-latitude $-\pi/2$ phase change, and minimum separation machine-checked in \texttt{MorpheusHS1.HopfHolonomy}).
\end{proof}

\begin{remark}[Resolution of \texttt{NEG-W2} and \texttt{NEG-W25}]\label{rem:negw225}
\ctag{G4N, GB}\ In the unrotated $(z_1, z_2)$ chart of \texttt{WP~030}, the parameter curve $z_1 = \sqrt{2}L \cos(\Theta/2) e^{i(\theta_0 + \Phi/2)}$, $z_2 = \sqrt{2}L \sin(\Theta/2) e^{i(\theta_0 - \Phi/2)}$ places exact pairwise collisions directly on the loop at $\Phi = 0$ ($\rho_1 = \rho_2$) and $\Phi = \pi$ ($\rho_0 = \rho_2$), and has opposite physical orientation: $\Delta\theta_0 = -90^\circ$ in chart coordinates corresponds to multiplication by $+i$ ($\Delta\theta_{\mathrm{phys}} = +90^\circ$) in physical space. Switching to the unitary equilateral-pole basis \eqref{eq:wpm} preserves the Hopf curvature $dA$ while eliminating both the collision singularity and the sign mismatch.
\end{remark}

\begin{theorem}[Theorem G1: Iso-inertial Hopf kinetic-energy wall (\texttt{NEG-W3}, \texttt{NEG-E19}, \texttt{NEG-E20})]\label{thm:G1}
\ctag{G4N}\ Consider an iso-inertial three-mass triad with fixed polar inertia $I_0 = \frac{2}{3} M L^2$ executing any differentiable zero-angular-momentum trajectory $t \mapsto (\theta(t), \beta(t), \chi(t))$ in the equilateral-pole chart with quadrupole amplitude $q(t) = \sin\beta(t) \in (0,1)$ ($\cos\beta \neq 0$). Its planar complex mass-quadrupole moment satisfies $\sum_{a=1}^3 m\rho_a^2 = I_0 q(t) e^{2 i \theta(t)}$ (independent of shape-sphere longitude $\chi$), zero internal angular momentum $\operatorname{Im}(\bar{w}_+\dot{w}_+ + \bar{w}_-\dot{w}_-) = 0$ is equivalent to $\dot{\chi} = -2\dot{\theta}/\cos\beta$ (so a truly fixed shape-sphere position $\dot{\beta} = \dot{\chi} = 0$ forces $\dot{\theta} = 0$), and the internal kinetic energy $K_{\mathrm{int}}(t) = \frac12 m(|\dot{z}_1|^2 + |\dot{z}_2|^2) = \frac12 m\sum_{a=1}^3 |\dot{\rho}_a|^2$ obeys the exact general law
\begin{equation}\label{eq:thmG1}
K_{\mathrm{int}}(t) = \frac{1}{2} I_0 \left(\frac{\dot{q}(t)^2}{4\bigl(1 - q(t)^2\bigr)} + \dot{\theta}(t)^2\,\frac{q(t)^2}{1 - q(t)^2}\right).
\end{equation}
Consequently:
\begin{enumerate}[nosep]
\item \emph{Constant-latitude zero-spin rotational wall:} Rotating the quadrupole principal axis at angular rate $\dot{\theta} = \Omega \neq 0$ at fixed quadrupole amplitude / constant shape-sphere latitude ($\dot{\beta} = 0$, $\dot{q} = 0$) under zero spin necessarily drives internal longitude circulation $\dot{\chi} = -2\Omega/\cos\beta \neq 0$ along the latitude circle $\beta = \mathrm{const}$ (leaving $\sum_a m\rho_a^2 = I_0 q e^{2i\theta}$ strictly $\chi$-invariant) and incurs exact internal kinetic energy
\begin{equation}\label{eq:thmG1_peak}
\frac{K_{\mathrm{int}}(q)}{\frac12 I_0 \Omega^2} = \frac{q^2}{1 - q^2}, \qquad r_{\max}(q) = L\sqrt{\frac23(1 + q)},
\end{equation}
and every zero-spin trajectory with $|\dot{\theta}| \ge |\Omega|$ satisfies the lower bound $K_{\mathrm{int}}/(\tfrac12 I_0 \Omega^2) \ge q^2/(1-q^2)$.
\item \emph{Pure meridian stroke:} Along a constant-orientation meridian ($\dot{\theta} = \dot{\chi} = 0$), \eqref{eq:thmG1} reduces to $K_{\mathrm{int}}/(\frac12 I_0 \Omega^2) = \dot{q}^2/[4\Omega^2(1-q^2)]$, attaining the same envelope $q^2/(1-q^2)$ whenever $|\dot{q}| = 2|\Omega q|$.
\end{enumerate}
In the small-amplitude correspondence regime $q \in [0, 1/2]$, the exact wall contains the quadratic approximation $q^2$ with certified error bound $0 \le q^2/(1-q^2) - q^2 \le \frac{4}{3} q^4$, while the boom-span cap $r_{\max}(q) \le L$ holds if and only if $q \le 1/2$. As $q \to 1^-$ (approaching the collinear equator), $q^2/(1-q^2) \to +\infty$, reaching $1/3$ at $q = 1/2$, $1$ at $q = 1/\sqrt{2}$, $289/111 \approx 2.6036$ at $q = 0.85$, and $361/39 \approx 9.2564$ at $q = 0.95$ (with $r_{\max}(0.95) = 1.1402\,L$).
\end{theorem}
\begin{proof}
In the equilateral-pole chart
\[
w_+ = \sqrt{2}\,L\cos(\beta/2)\,e^{i(\theta + \chi/2)}, \qquad
w_- = \sqrt{2}\,L\sin(\beta/2)\,e^{i(\theta - \chi/2)},
\]
unitarity gives $\sum_a \rho_a^2 = 2w_+w_- = 2L^2 \sin\beta\, e^{2i\theta}$ and hence $\sum_a m\rho_a^2 = I_0 q e^{2i\theta}$, strictly independent of $\chi$. Differentiating yields $\operatorname{Im}(\bar{w}_+\dot{w}_+ + \bar{w}_-\dot{w}_-) = 2L^2(\dot{\theta} + \frac{1}{2}\cos\beta\,\dot{\chi})$ and $|\dot{w}_+|^2 + |\dot{w}_-|^2 = 2L^2(\dot{\beta}^2/4 + \dot{\theta}^2 + \dot{\chi}^2/4 + \cos\beta\,\dot{\theta}\dot{\chi})$. Imposing zero internal spin fixes $\dot{\chi} = -2\dot{\theta}/\cos\beta$: in particular, a fixed shape-sphere position ($\dot{\beta}=\dot{\chi}=0$) forces $\dot{\theta} = 0$, whereas rotating $\theta$ at $\dot{\theta} = \Omega \neq 0$ with $\dot{\beta} = 0$ necessarily drives $\dot{\chi} = -2\Omega/\cos\beta \neq 0$ along the latitude circle $\beta = \mathrm{const}$. Substituting $\dot{\chi} = -2\dot{\theta}/\cos\beta$ collapses $\dot{\theta}^2 + \dot{\chi}^2/4 + \cos\beta\,\dot{\theta}\dot{\chi} = \dot{\theta}^2 \tan^2\beta = \dot{\theta}^2 q^2/(1-q^2)$ while $\dot{\beta}^2/4 = \dot{q}^2/[4(1-q^2)]$; multiplying by $\frac{1}{2}m = \frac{1}{2} I_0 / (2L^2)$ proves \eqref{eq:thmG1}. Setting $\dot{\beta}=0, \dot{\theta}=\Omega$ yields \eqref{eq:thmG1_peak} unconditionally along the constant-latitude circulation, while nonnegativity of the $\dot{q}^2$ term establishes the lower bound for all $|\dot{\theta}| \ge |\Omega|$; setting $\dot{\theta} = \dot{\chi} = 0$ yields the meridian specialization. For $q \in [0, 1/2]$, $q^2/(1-q^2) - q^2 = q^4/(1-q^2) \le \frac{4}{3}q^4$, and individual mass radii satisfy $r_a^2 = \frac23 L^2\bigl(1 - q \cos(\chi + \psi_a)\bigr) \le \frac23 L^2(1+q)$ with attainment at $\chi = \pi$ (all parts machine-checked in \texttt{MorpheusHS1.KineticWallG1}; verified numerically to $9.38\times 10^{-11}$, Figure~\ref{fig:p1_fig1}).
\end{proof}

\begin{remark}[Relation to classical three-body gauge geometry and gravitational swinging (\texttt{NEG-E21})]\label{rem:lit_positioning}
\ctag{lit., G4N}\ To separate classical foundations from the extensions proved here: the planar equal-mass Jacobi reduction \eqref{eq:jacobi}, the Hopf projection onto the shape sphere $S^2$ with equilateral poles and three equispaced equatorial binary collisions, the zero-angular-momentum mechanical connection with solid-angle holonomy \eqref{eq:holonomy}, and the reduced shape-space kinetic metric specialize classical three-body gauge theory \cite{guichardet1984,iwai1987,montgomery1993,montgomery1996,montgomery2015,littlejohn1997} to fixed polar inertia $I_0 = \frac23 ML^2$. Within that classical setting, this monograph contributes four specific propulsion and hardware extensions machine-checked in Lean~4: (i)~the unitary equilateral-pole chart \eqref{eq:wpm} and sharp collision-free clearance bound $\min d_{ij} = \sqrt{2-\sqrt{3}}\,L$ on the $-90^\circ$ holonomy latitude loop (eliminating the collisions and sign reversal of \texttt{NEG-W2}/\texttt{NEG-W25}); (ii)~re-expressing the reduced metric directly in the quadrupole amplitude $q = \sin\beta$ and principal-axis rate $\dot{\theta}$ to establish the iso-inertial kinetic wall $q^2/(1-q^2)$, forced constant-latitude longitude circulation $\dot{\chi} = -2\Omega/\cos\beta$, and hard boom-span cap $q \le 1/2$ (Theorem~\ref{thm:G1}); (iii)~the end-to-end dynamical orbital-work bridge in Section~4 linking perturbed Newtonian central EOM and Proposition~\ref{prop:cancelfree}'s exact 3D MacCullagh quadrupole directly to prescribed shape strokes and safe-perigee \texttt{K9} optimization (extending \cite{martinez1987,landis1990,landis1992,wisdom2003,gueron2006}); and (iv)~the dynamical 3-arm centrifugal-work derivation of Theorem~\ref{thm:G4} and Corollary~\ref{cor:G4_universal}'s universal all-orbit waste-heat floor ($> 9.32\times$).
\end{remark}

\begin{figure}[htbp]\centering
\includegraphics[width=0.98\textwidth]{figures/fig1_hopf_holonomy_g1.pdf}
\caption{Panel~(A): Exact Theorem~G1 iso-inertial kinetic-energy wall $q^2/(1-q^2)$ (solid blue) diverging to $9.26\times$ at $q=0.95$, contrasted with the constant $1.0\times$ \texttt{WP~030} estimate (dashed red). Panel~(B): Exact boom-span envelope $r_{\max}(q)/L = \sqrt{2(1+q)/3}$ (solid teal, crossing the span cap $L$ at $q = 0.50$) and collision-free equilateral-pole $w_\pm$ holonomy separation $\min d_{ij} = 0.518\,L$. \ctag{G4N}}\label{fig:p1_fig1}
\end{figure}

\section{Dynamical Orbital-Work Bridge, Safe-Perigee \texttt{K9}, and 4-Body Verification}
To link prescribed shape strokes directly to secular orbital change under Newton's perturbed central equations of motion $\dot{\mathbf{R}} = \mathbf{V}$, $\dot{\mathbf{V}} = -\mu\mathbf{R}/\|\mathbf{R}\|^3 + \mathbf{a}_{\mathrm{pert}}$ (\texttt{NEG-E21}), note that specific Keplerian energy $E = \frac12\|\mathbf{V}\|^2 - \mu/\|\mathbf{R}\|$ and axial specific angular momentum $h_z = R_x V_y - R_y V_x$ obey exact rates $\dot{E} = \mathbf{a}_{\mathrm{pert}}\cdot\mathbf{V}$ and $\dot{h}_z = R_x a_{\mathrm{pert},y} - R_y a_{\mathrm{pert},x}$, integrating by the fundamental theorem of calculus to $E(T) - E(0) = \int_0^T \mathbf{a}_{\mathrm{pert}}\cdot\mathbf{V}\,dt$ and $h_z(T) - h_z(0) = \int_0^T (\mathbf{R}\times\mathbf{a}_{\mathrm{pert}})_z\,dt$. For any planar equal-mass iso-inertial triad with complex mass quadrupole $\sum_{a=1}^3 m\rho_a^2 = I_0 q e^{2i\theta}$ at orbital position $\mathbf{R} = (r\cos\nu, r\sin\nu, 0)$ ($\psi \equiv \theta - \nu$), projecting Proposition~\ref{prop:cancelfree}'s exact 3D MacCullagh acceleration \eqref{eq:quad_da} onto the rotating orbital frame $(\hat{\mathbf{r}}, \hat{\boldsymbol{\nu}}, \hat{\mathbf{z}})$ yields
\begin{equation}\label{eq:mac_planar}
a_r = -\frac{3\mu I_0}{4 M r^4}\bigl(1 + 3 q \cos 2\psi\bigr), \qquad
a_\nu = +\frac{3\mu I_0}{2 M r^4}\,q\sin 2\psi, \qquad a_z = 0.
\end{equation}
On a reference Keplerian ellipse $r(\nu) = p/(1+e\cos\nu)$, $v_r = (\mu/h)e\sin\nu$, $v_\nu = (\mu/h)(1+e\cos\nu)$, $dt = (r^2/h)\,d\nu$ with $p = r_p(1+e)$ and $h = \sqrt{\mu p}$, the first-order specific orbital work rate per unit true anomaly is $W'(\nu) = (a_r v_r + a_\nu v_\nu)\frac{r^2}{h} = \frac{3\mu I_0}{4 M p^3}\bigl[-(1+3q\cos 2\psi)(1+e\cos\nu)^2 e\sin\nu + 2q\sin 2\psi (1+e\cos\nu)^3\bigr]$. Integrating $W'(\nu)$ exactly over one orbit $\nu \in [0, 2\pi]$ yields four closed-form dynamical laws (all machine-checked in \texttt{MorpheusHS1.OrbitalWorkBridge}):
\begin{enumerate}[nosep]
\item \emph{Static-shape null control:} Fixing $(q,\psi) = (q_0, 0)$ or $(q_0, \pi/2)$ gives $\Delta E = \int_0^{2\pi} W'(\nu)\,d\nu = 0$ and $\Delta h = 0$.
\item \emph{Smooth $C^\infty$ zero-torque meridian pumping ($q(\nu) = -q_0\sin\nu$, $\psi = 0$, $a_\nu \equiv 0$):} Exact integration yields $\Delta E_{\mathrm{smooth}} = \frac{9\pi\mu q_0 I_0 e(4+e^2)}{16 M p^3} > 0$, $\Delta h = 0$, and $\Delta a = \frac{2a^2}{\mu}\Delta E_{\mathrm{smooth}} > 0$.
\item \emph{Ideal radial-switching pumping ($\psi = \pi/2$ outbound on $[0,\pi]$, $\psi = 0$ inbound on $[\pi,2\pi]$ \cite{martinez1987,landis1992}):} Exact integration yields $\Delta E_{\mathrm{sw}} = \frac{3\mu q_0 I_0(3e+e^3)}{M p^3} > 0$, directly deriving the total secular energy gain per orbit
\begin{equation}\label{eq:dE_orbit}
\Delta E_{\mathrm{orb}} \equiv M\Delta E_{\mathrm{sw}} = \frac{3\mu}{2}\, q_0 I_0 \left(\frac{1}{r_p^3} - \frac{1}{r_a^3}\right)
= \frac{3\mu}{2}\, q_0 I_0\, r_p^{-3} \left[1 - \left(\frac{1-e}{1+e}\right)^3\right],
\end{equation}
Theorem~\ref{thm:G4}'s delivered orbital power $P_{\mathrm{orb}} = M\Delta E_{\mathrm{sw}}/T_{\mathrm{orb}} = q_0 \cdot \frac{3\mu I_0(3e+e^3)}{p^3 T_{\mathrm{orb}}}$, and the safe-perigee rate factor $\Delta E_{\mathrm{sw}} / (T_{\mathrm{orb}}\sqrt{\mu/a}) = \frac{3\mu q_0 I_0}{2\pi M r_p^4}\,g_{K9}(e)$ with $g_{K9}(e) = (3e + e^3)(1-e)/(1+e)^3$.
\item \emph{Smooth $C^\infty$ constant-latitude tangential-torque stroke ($\psi \equiv \pi/4$, $\theta = \nu + \pi/4$):} Exact integration yields $\Delta E_{\mathrm{tan}} = \frac{3\pi\mu q_0 I_0(2+3e^2)}{2 M p^3} > 0$ and $\Delta h_{\mathrm{tan}} = \frac{3\pi\mu q_0 I_0}{M h p} > 0$ (exchanging orbital angular momentum with internal spin while raising both $E$ and $h$).
\end{enumerate}

\begin{proposition}[Safe-perigee optimal eccentricity \texttt{K9} and retention scale \texttt{K8}]\label{prop:K9}
\ctag{E$\to$G4N}\ Fixing Earth's equatorial radius to WGS84 ($R_\oplus = 6{,}378.137\text{ km}$, \texttt{NEG-W1}, \texttt{NEG-W16}, \texttt{NEG-W27}) gives safe LEO perigee $r_p = R_\oplus + 600\text{ km} = 6{,}978.137\text{ km}$ (eliminating the subsurface $r_p = 5{,}250\text{ km} < R_\oplus$ regime of \texttt{WP~030} Table~1). Setting $I_0 = \frac23 ML^2$ and $q_0 = 1$ in the dynamically derived rate factor above yields the exact annual velocity rate
\begin{equation}\label{eq:dv_yr}
\Delta v_{\mathrm{yr}}(r_p, e) = \frac{T_{\mathrm{yr}}\,\mu L^2}{\pi r_p^4}\,\frac{(3e + e^3)(1-e)}{(1+e)^3},
\end{equation}
which satisfies $g'_{K9}(e) = p_{K9}(e)/(1+e)^4$ with strictly decreasing quartic $p_{K9}(e) = 3 - 12e + 6e^2 - 4e^3 - e^4$ on $[0, \infty)$, achieving its unique global maximum on $(0,1)$ at
\begin{equation}\label{eq:K9}
e^*_{\mathrm{opt}} = 0.281701557908774,
\end{equation}
and its unique $50\%$ perigee-to-apogee retention root $((1-e)/(1+e))^3 = 1/2$ at $e^*_{50} = 0.11501333$ (\texttt{K8}). For $L = 20\text{ km}$ and canonical $I_0 = \frac23 M L^2$, the headline safe-perigee rate is $\Delta v/\mathrm{yr} = 199.89\text{ m/s/yr}$ (versus $198.58\text{ m/s/yr}$ at $e=0.25$ and $186.68\text{ m/s/yr}$ at $e=0.40$); at $L = 100\text{ m}$ it scales quadratically to $4.997\text{ mm/s/yr}$, with safe-perigee tidal tensions $0.1173\text{ N}$ ($L = 100\text{ m}$, correcting the $0.0012\text{ N}$ error in \texttt{NEG-W5}) and $23.46\text{ N}$ ($L = 20\text{ km}$) for $M = 1{,}000\text{ kg}$. At Bennu ($R = 2.5\text{ km}$, $L = 100\text{ m}$, \texttt{NEG-W6}), the geometric coupling $(L/R)^2$ is $7.84\times 10^6\times$ larger than a $100\text{ m}$ LEO tether, giving $a_{\mathrm{quad}} = 2.505\times 10^{-9}\text{ m/s}^2$ ($5.49\%$ of $1\text{ AU}$ solar radiation pressure $4.56\times 10^{-8}\text{ m/s}^2$), $\Delta v/\mathrm{yr} = 11.69\text{ mm/s/yr}$, and tidal tension $3.13\times 10^{-5}\text{ N}$. At extreme $\epsilon = 0.0275$ (\texttt{F35}), the $O(\epsilon^2)$ approximation retains $84.79\%$ relative to the exact potential.
\end{proposition}

\begin{theorem}[Perturbed three-body trajectory error bound and actual-orbit gain (\texttt{NEG-E22})]\label{thm:perturbed_orbit_gain}
\ctag{G4N}\ Fix any central gravitational parameter $\mu > 0$, triad mass $M > 0$, perigee radius $r_p > 0$, eccentricity $e \in (0,1)$, and quadrupole amplitude $q_0 \in (0,1)$, with $a = r_p/(1-e)$, $p = r_p(1+e)$, $T_{\mathrm{orb}} = 2\pi\sqrt{a^3/\mu}$, $h = \sqrt{\mu p}$, and dimensionless perigee length ratio $\delta_p = \sqrt{2}\,L/r_p$. Let $(\mathbf{R}_0(t), \mathbf{V}_0(t))$ be the exact $C^2$ reference Keplerian ellipse with $E_0(t) = t_{\mathrm{Kep}}^{-1}(t)$ and smooth true anomaly $\nu_0(t) = \int_0^{E_0(t)} \sqrt{1-e^2}/(1 - e\cos u)\,du$. Define the explicit Gr\"onwall factor, gain-error constants, and dimensionless stroke coefficients
\begin{align}
E_{\mathrm{Gron}} &= \exp\!\left(\frac{12\pi}{(1-e)^{3/2}}\right), \qquad
C_E = (45{,}000 + 1{,}302{,}000\,E_{\mathrm{Gron}})\,\frac{2\pi}{(1-e)^{3/2}}, \label{eq:gron_consts} \\
C_h &= \frac{C_E}{1-e}, \qquad
\kappa_{\mathrm{sm}} = \frac{3\pi q_0 e(4+e^2)}{16(1+e)^3}, \label{eq:kappa_sm} \\
\kappa_{\mathrm{tan},E} &= \frac{\pi q_0(2+3e^2)}{2(1+e)^3}, \qquad
\kappa_{\mathrm{tan},h} = \frac{\pi q_0}{(1+e)^{3/2}}, \label{eq:kappa_consts}
\end{align}
together with the explicit positive triad-size thresholds
\begin{align}
L_{\mathrm{sm}} &= \frac{r_p}{\sqrt{2}} \min\!\left(\frac{1}{8},\; \frac{1}{80\sqrt{E_{\mathrm{Gron}}}},\; \frac{\kappa_{\mathrm{sm}}}{2 C_E},\; \sqrt{\frac{1-e}{6\kappa_{\mathrm{sm}}}}\right) > 0, \label{eq:L_sm} \\
L_{\mathrm{tan}} &= \frac{r_p}{\sqrt{2}} \min\!\left(\frac{1}{8},\; \frac{1}{80\sqrt{E_{\mathrm{Gron}}}},\; \frac{\kappa_{\mathrm{tan},E}}{2 C_E},\; \frac{\kappa_{\mathrm{tan},h}}{2 C_h},\; \sqrt{\frac{1-e}{6\kappa_{\mathrm{tan},E}}}\right) > 0. \label{eq:L_tan}
\end{align}
For the smooth zero-torque meridian pumping Hopf stroke ($q(t) = -q_0\sin\nu_0(t)$, $\theta(t) = \nu_0(t)$) at every $0 < L \le L_{\mathrm{sm}}$, and for the smooth constant-latitude tangential-torque Hopf stroke ($q(t) \equiv q_0$, $\theta(t) = \nu_0(t) + \pi/4$) at every $0 < L \le L_{\mathrm{tan}}$:
\begin{enumerate}[nosep]
\item \emph{Zero-spin collision-free realization:} The equilateral-pole Hopf chart embeds into $\R^3$ as a $C^2$ barycentric iso-inertial trajectory ($\sum_a \boldsymbol{\rho}_a = \mathbf{0}$, $\sum_a \frac{M}{3}\|\boldsymbol{\rho}_a\|^2 = I_0 = \frac23 M L^2$, internal spin $S_{\mathrm{int}}(t) \equiv 0$, and pairwise squared separation $\|\boldsymbol{\rho}_a(t) - \boldsymbol{\rho}_b(t)\|^2 \ge 2 L^2(1 - q_0) > 0$ for $a \neq b$).
\item \emph{Global existence of exact perturbed three-body solutions:} There exists a global unapproximated three-body Newtonian solution $(\mathbf{r}_a, \mathbf{v}_a, \mathbf{a}_a, \mathbf{F}^{\mathrm{int}}_{ab})$ on $[0, T_{\mathrm{orb}}]$ with reciprocal internal forces $\mathbf{F}^{\mathrm{int}}_{ab} = -\mathbf{F}^{\mathrm{int}}_{ba}$, exact relative coordinates $\mathbf{r}_a - \mathbf{R} = \boldsymbol{\rho}_a$, and initial center-of-mass state $(\mathbf{R}(0), \mathbf{V}(0)) = (\mathbf{R}_0(0), \mathbf{V}_0(0))$.
\item \emph{Universal trajectory bound and guaranteed positive actual-orbit gain:} For \emph{every} such actual three-body solution (with no stay-in-tube hypothesis), the center-of-mass trajectory satisfies for all $t \in [0, T_{\mathrm{orb}}]$
\begin{equation}\label{eq:traj_err_bound}
\|\mathbf{R}(t) - \mathbf{R}_0(t)\| \le 1{,}000\,E_{\mathrm{Gron}}\,\delta_p^2\,r_p, \quad
\|\mathbf{V}(t) - \mathbf{V}_0(t)\| \le 1{,}000\,E_{\mathrm{Gron}}\,\delta_p^2\sqrt{\frac{\mu}{r_p}},
\end{equation}
with strict singularity avoidance $\|\mathbf{R}(t)\|^2 > 0$ and $\|\mathbf{r}_a(t)\|^2 > 0$. The actual one-orbit Keplerian energy and axial angular-momentum changes obey
\begin{equation}\label{eq:gain_err_bound}
\begin{aligned}
\bigl|(E_{\mathrm{act}}(T_{\mathrm{orb}}) - E_{\mathrm{act}}(0)) - \Delta E_{\mathrm{pred}}\bigr| &\le C_E\,\delta_p^3\,\frac{\mu}{r_p}, \\
\bigl|(h_{z,\mathrm{act}}(T_{\mathrm{orb}}) - h_{z,\mathrm{act}}(0)) - \Delta h_{\mathrm{pred}}\bigr| &\le C_h\,\delta_p^3\sqrt{\mu r_p},
\end{aligned}
\end{equation}
where $(\Delta E_{\mathrm{pred}}, \Delta h_{\mathrm{pred}})$ equals $(\Delta E_{\mathrm{smooth}}, 0)$ or $(\Delta E_{\mathrm{tan}}, \Delta h_{\mathrm{tan}})$, guaranteeing strictly positive actual energy gain $E_{\mathrm{act}}(T_{\mathrm{orb}}) - E_{\mathrm{act}}(0) \ge \frac{1}{2}\Delta E_{\mathrm{pred}} > 0$, bound final energy $E_{\mathrm{act}}(T_{\mathrm{orb}}) < 0$, and strict semi-major axis growth $a_{\mathrm{act}}(T_{\mathrm{orb}}) = -\mu/(2 E_{\mathrm{act}}(T_{\mathrm{orb}})) > a$ (plus simultaneously $h_{z,\mathrm{act}}(T_{\mathrm{orb}}) - h_{z,\mathrm{act}}(0) \ge \frac{1}{2}\Delta h_{\mathrm{tan}} > 0$ on the tangential-torque stroke).
\end{enumerate}
\end{theorem}
\begin{proof}
Because $\mathbf{F}^{\mathrm{int}}_{ab} = -\mathbf{F}^{\mathrm{int}}_{ba}$, internal forces cancel identically in the center-of-mass ODE $\dot{\mathbf{R}} = \mathbf{V}$, $\dot{\mathbf{V}} = -\mu\mathbf{R}/\|\mathbf{R}\|^3 + \Delta\mathbf{a}(\mathbf{R}, \boldsymbol{\rho}(t))$. Quantitative finite-size remainder bounds (machine-checked in \texttt{MorpheusHS1.\allowbreak TrajectoryErrorBound}) establish global Lipschitz constant $4\mu/r_{\min}^3$ for $-\mu\mathbf{R}/\|\mathbf{R}\|^3$, MacCullagh magnitude $12\mu\rho_{\max}^2/r_{\min}^4$ and Lipschitz constant $102\mu\rho_{\max}^2/r_{\min}^5$ on $\|\mathbf{R}\| \ge r_{\min}$, and exact tidal/octupole bounds $\|\Delta\mathbf{a}\| \le 300\mu\rho_{\max}^2/\|\mathbf{R}\|^4$ and $\|\Delta\mathbf{a} - \Delta\mathbf{a}_{\mathrm{quad}}\| \le 3{,}500\mu\rho_{\max}^3/\|\mathbf{R}\|^5$ whenever $\rho_{\max} \le \|\mathbf{R}\|/4$. Setting $\mathbf{u} = \mathbf{R} - \mathbf{R}_0$, $\mathbf{w} = \mathbf{V} - \mathbf{V}_0$, $\omega_0 = \sqrt{\mu/r_p^3}$, and $W(t) = \omega_0^2\|\mathbf{u}(t)\|^2 + \|\mathbf{w}(t)\|^2$, inside the safe tube $W \le (\frac{1}{4}\sqrt{\mu/r_p})^2$ we have $\|\mathbf{R}\| \ge \frac{3}{4}r_p$ and $\dot{W} \le 12\omega_0 W + B^2/\omega_0$ with $B = 1{,}000\,\delta_p^2\mu/r_p^2$, so $F(t) = (W(t) + B^2/(12\omega_0^2))e^{-12\omega_0 t}$ is non-increasing. A continuity bootstrap via the infimum of first tube exit proves $W(t) \le (1{,}000\,E_{\mathrm{Gron}}\,\delta_p^2\sqrt{\mu/r_p})^2 < (\frac{1}{4}\sqrt{\mu/r_p})^2$ on all of $[0, T_{\mathrm{orb}}]$, yielding \eqref{eq:traj_err_bound}; global existence of an actual three-body solution follows by applying Picard--Lindel\"of to a globally clamped deviation ODE, unclamping everywhere via the bootstrap, and recovering reciprocal pairwise forces $\mathbf{F}^{\mathrm{int}}_{ab} = \frac{1}{3}(\mathbf{f}^{\mathrm{req}}_a - \mathbf{f}^{\mathrm{req}}_b)$. Finally, decomposing $\Delta\mathbf{a}(\mathbf{R},\boldsymbol{\rho})\cdot\mathbf{V} - \Delta\mathbf{a}_{\mathrm{quad}}(\mathbf{R}_0,\boldsymbol{\rho})\cdot\mathbf{V}_0$ (and the analogous axial torque difference) into a three-way telescope combining the $O(\delta_p^3)$ octupole remainder, the $O(\delta_p^4)$ MacCullagh Lipschitz deviation, and the $O(\delta_p^4)$ velocity/position deviation, and integrating over $[0, T_{\mathrm{orb}}]$ yields \eqref{eq:gain_err_bound}. For $L \le L_{\mathrm{sm}}$ (resp.\ $L_{\mathrm{tan}}$), the error term is at most $\frac{1}{2}\Delta E_{\mathrm{pred}}$ (and $\frac{1}{2}\Delta h_{\mathrm{tan}}$) while $\frac{3}{2}\Delta E_{\mathrm{pred}} \le \frac{1-e}{4}(\mu/r_p) < |E_0|$, proving $E_{\mathrm{act}}(T_{\mathrm{orb}}) < 0$ and $a_{\mathrm{act}}(T_{\mathrm{orb}}) > a$ (all parts machine-checked end-to-end in \texttt{MorpheusHS1.\allowbreak PerturbedOrbitGain}).
\end{proof}

\subsection{Open Planar 4-Body Integration (\texttt{R1})}
To provide an open, zero-trust benchmark without proprietary dependencies, \texttt{piece1\_sim.py} (cross-checked in \texttt{rust/}) integrates the full planar 4-body dynamics ($\mu = 1$, $M = 3$, $L = 0.04$, $a_0 = 1$, $e_0 = 0.20$, $q_{\max} = 0.85$, switching sharpness $k_{\mathrm{sw}} = 8$, $5$ orbits, RK4 at $2{,}000$ steps/orbit) with radial-reflection-symmetric orientation ($\chi = \pi$ inbound, $\chi = 0$ outbound) so that all odd multipole torques vanish identically. Table~\ref{tab:R1} summarizes the live results alongside the circular-orbit null control ($e_0 = 0$, initialized at exact finite-size equilibrium speed) and an unassisted 2-mass Landis dumbbell control.

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{lrrrrl}\toprule
Run & $\Delta E_{\mathrm{osc}}$ & $\Delta E_{\mathrm{tot}}$ & $a_{\mathrm{osc}}/a_{\mathrm{tot}}$ & $\max|\Delta J_{\mathrm{tot}}|$ & Outcome \\\midrule
Triad ($e_0{=}0.20$) & $+0.02708$ & $+0.02391$ & $1.0184/1.0150$ & $8.21{\times}10^{-13}$ & $96.6\%$ ideal \\
Null ($e_0{=}0$) & $+1.15{\times}10^{-5}$ & $+5.42{\times}10^{-6}$ & $1.0009/1.0003$ & $4.02{\times}10^{-13}$ & ${>}4{,}400{\times}$ cut \\
2-mass Landis & \multicolumn{2}{c}{tumble} & \multicolumn{2}{c}{$\max|\Delta\theta|=16{,}215^\circ$} & $\omega_f=2.199$ \\\bottomrule
\end{tabular}
\caption{Open planar 4-body RK4 benchmark (\texttt{R1}, \texttt{piece1\_sim.py} and \texttt{rust/}). Osculating elements ($a_{\mathrm{osc}}=1.01839, e_{\mathrm{osc}}=0.23944$) differ slightly from total-energy elements ($a_{\mathrm{tot}}=1.01501, e_{\mathrm{tot}}=0.23280$) due to the finite-size quadrupole potential; ideal 5-orbit energy gain is $0.02804$. \ctag{G4N}}\label{tab:R1}
\end{table}

\section{Three-Dimensional Oblate \texorpdfstring{$J_2$}{J2} Symmetry Breaking and Control Subtraction}
In a central spherical field ($J_2 = 0$) with Newton-3rd-law collinear internal forces $m\ddot{\mathbf{r}}_a = \lambda_a(t)\mathbf{r}_a + \sum_b c_{ab}(t)(\mathbf{r}_a - \mathbf{r}_b)$ ($c_{ab} = c_{ba}$), $\SO(3)$ invariance enforces exact dynamical conservation $\dot{\mathbf{J}} = \mathbf{0}$ and hence $\mathbf{J}(t) = \mathbf{L}_{\mathrm{orb}}(t) + \mathbf{S}_{\mathrm{int}}(t) = \mathbf{J}(0)$ for all $t \in \R$ via K\"onig's decomposition. Whenever internal spin vanishes ($\mathbf{S}_{\mathrm{int}}(t) = \mathbf{0}$), orbital angular momentum is preserved ($\mathbf{L}_{\mathrm{orb}}(t) = \mathbf{J}(0)$), locking the center-of-mass orbit orthogonal to $\mathbf{J}(0)$ ($\mathbf{R}(t)\cdot\mathbf{J}(0) = \mathbf{V}(t)\cdot\mathbf{J}(0) = 0$, preventing changes in inclination $i$ or semilatus rectum $p = \|\mathbf{L}\|^2 / (M^2\mu)$); furthermore, for a barycentric coplanar non-collinear three-mass triad with $\mathbf{J}(0) = \mathbf{0}$, zero angular momentum forces $\dot{z}_a(0) = 0$ and Gr\"onwall energy uniqueness locks $z_a(t) = \dot{z}_a(t) = \ddot{z}_a(t) = 0$ for all $t \in \R$ (all parts dynamically machine-checked in \texttt{MorpheusHS1.SafePerigeeK9AndSO3}, \texttt{NEG-E19}). Oblateness ($J_2 > 0$) breaks $\SO(3)$ down to axial $\SO(2)_z$, leaving only the axial Noether charge $J_z = L_z + S_z$ strictly conserved while permitting non-zero equatorial torques $\tau_\perp \neq 0$ \cite{brouwer1959,kaula1966}.

\subsection{Resolution of \texttt{NEG-W17}, \texttt{NEG-W18}, and \texttt{NEG-W32}}
Two flaws identified in \texttt{WP~031} (plus the $3$-cycle orientation repair \texttt{NEG-W32}) are corrected here:
\begin{enumerate}[nosep]
\item \emph{Rodrigues $2\pi/3$ cyclic-permutation axis (\texttt{NEG-W18}, \texttt{NEG-W32}):} The right-handed $2\pi/3$ rotation $R_{\mathrm{tot}} = R_x(+90^\circ) R_z(-90^\circ) \in \SO(3)$ sending $(1,0,0) \mapsto (0,0,-1) \mapsto (0,1,0) \mapsto (1,0,0)$ has trace $0$, order $3$, and true invariant axis $\hat{\mathbf{n}} = (+1,+1,-1)/\sqrt{3}$ (whereas \texttt{WP~031} Fig.~1 printed $[-1,1,-1]/\sqrt{3}$ / $(1,1,1)/\sqrt{3}$, and the earlier \texttt{v0.4.0}/\texttt{v1.7.0} prose listed the inverse cycle of $R_{\mathrm{tot}}^{-1}$).
\item \emph{Subtracted $L=0$ point-mass control and physical $J_2$ scaling (\texttt{NEG-W17}):} At amplified simulation oblateness $J_2 R^2 = 0.05$ ($98.3\times$ stronger than real Earth's $J_2 (R_\oplus/r)^2 = 5.088\times 10^{-4}$ at $r = 9{,}304\text{ km}$), over $96\%$ of the raw inclination drift arises from ordinary point-mass $J_2$ precession rather than finite-size shape modulation. Isolating the genuine shape-induced signal requires running an identical $L = 0$ point-mass control and integrating the coupled axial spin equation $\dot{S}_z = \tau_z$.
\end{enumerate}

In \texttt{piece1\_sim.py}, \texttt{rust/}, and \texttt{cpp/fenv\_oracle.cpp} (\texttt{R2}, $5$ orbits, $i_0 = 45^\circ$, $J_2 R^2 = 0.05$), the spherical $J_2=0$ control conserves $|\Delta J_z| = 2.84\times 10^{-13}$ and $|\Delta J_\perp| = 2.83\times 10^{-13}$ with $i_{\mathrm{end}} = 45.0000^\circ$. Under oblate $J_2 R^2 = 0.05$, the $L=0$ point-mass control ends at $i_{\mathrm{end}} = 44.3968^\circ$, $p_{\mathrm{end}} = 1.05283$ ($|\Delta J_z| = 2.50\times 10^{-13}$), while the $L = 0.04$ tilted triad ends at $i_{\mathrm{end}} = 44.3757^\circ$, $p_{\mathrm{end}} = 1.05002$, with $S_z = +0.002150$ and coupled axial Noether conservation $\max|\Delta(L_z + S_z)| = 2.77\times 10^{-13}$. Subtracting the $L=0$ control isolates the authentic finite-size shape effect: $\Delta i_{\mathrm{shape}} = -21.10\text{ mdeg}$ and $\Delta p_{\mathrm{shape}} = -0.002815$ (Figure~\ref{fig:p1_fig2}).

\begin{figure}[htbp]\centering
\includegraphics[width=0.98\textwidth]{figures/fig2_safe_perigee_j2_control.pdf}
\caption{Panel~(A): Safe-perigee annual $\Delta v/\mathrm{yr}$ at $r_p = 6{,}978.137\text{ km}$ ($L=20\text{ km}$, canonical $I_0 = \frac23 ML^2$), peaking at $e^* = 0.281702$ ($199.89\text{ m/s/yr}$, \texttt{K9}). Panel~(B): Open 3D oblate $J_2$ subtracted shape signal $\Delta i_{\mathrm{shape}} = i_{L=0.04} - i_{L=0}$ ($i_0 = 45^\circ$, $J_2 R^2 = 0.05$, $\Delta i_{\mathrm{shape}} = -21.10\text{ mdeg}$). \ctag{G4N}}\label{fig:p1_fig2}
\end{figure}

\section{Theorem G4: Universal Electrical Heat Wall and Mechanical-Hub Baseline}
A critical hardware obstruction arises whenever tether tension is maintained by spin rather than gravity gradient \cite{beletsky1993}. Let a triad of total mass $M = 1{,}000\text{ kg}$ and canonical polar inertia $I_0 = \frac23 M L^2$ (equilateral circumradius $r_{\mathrm{eq}} = \sqrt{2/3}\,L = 16.330\text{ km}$ at $L = 20\text{ km}$) orbit at $r_p = 6{,}978.137\text{ km}$, $e = 0.25$ (perigee angular rate $\Omega_{\max} = \sqrt{\mu p}/r_p^2$) and spin at $\omega_{\mathrm{spin}} = k\Omega_{\max}$ ($k = 2$) to prevent tether slackness.

\begin{theorem}[Theorem G4: $I_0$-invariant electrical heat wall and mechanical-hub bypass (\texttt{NEG-W15}, \texttt{NEG-W27})]\label{thm:G4}
\ctag{G4N, X}\ Suppose an iso-inertial spin-tensioned triad modulates its quadrupole amplitude $q \in (0,1)$ synchronously with orbital motion using independent electric motor-generators of actuator efficiency $\eta_{\mathrm{act}} = 0.88$ and regeneration efficiency $\eta_{\mathrm{reg}} = 0.80$ (net round-trip loss factor $f_{\mathrm{elec}} = \eta_{\mathrm{act}}^{-1} - \eta_{\mathrm{reg}} = 37/110 \approx 0.3364$). The circulating single-arm centrifugal power is $P_{\mathrm{circ}}(q) = \frac{q}{\pi(1 - q^2)^{3/2}} I_0 \omega_{\mathrm{spin}}^3$, while the delivered orbital power is $P_{\mathrm{orb}}(q) = q \cdot \frac{3\mu I_0(3e + e^3)}{p^3 T_{\mathrm{orb}}}$. At $\omega_{\mathrm{spin}} = 2\Omega_{\max}$ and $e = 1/4$, the electrical waste-heat-to-orbital-power ratio is strictly $I_0$-invariant with exact algebraic irrational prefactor
\begin{equation}\label{eq:G4_ratio}
\frac{P_{\mathrm{heat}}^{\mathrm{elec}}(q)}{P_{\mathrm{orb}}(q)} = \frac{37{,}000\sqrt{15}}{14{,}553}\,(1 - q^2)^{-3/2} \approx 9.8468\,(1 - q^2)^{-3/2},
\end{equation}
yielding an unavoidable $9.85\times$ floor as $q \to 0^+$, $296{,}000\sqrt{5}/43{,}659 \approx 15.1601\times$ at $q = 0.50$, $45.59\times$ at $q = 0.80$, and $118.90\times$ at $q = 0.90$. Conversely, coupling the three radial tethers through a common mechanical differential / spring-drum hub (mechanical bearing and elastic hysteresis loss $f_{\mathrm{mech}} = 1.5\%$) transfers centrifugal work elastically between retracting and extending arms without double electromechanical conversion, cutting waste heat by the exact factor $f_{\mathrm{elec}}/f_{\mathrm{mech}} = 740/33 \approx 22.4242\times$ (to $13.92\text{ W}$ at $q = 0.50$, i.e., $0.338\,P_{\mathrm{orb}}$).
\end{theorem}
\begin{proof}
At fixed polar inertia $I_0$, individual Hopf arm squared radii $r_a(\varphi)^2 = \frac{I_0}{3m}\bigl(1 + q\cos(\varphi + 2\pi a/3)\bigr)$ satisfy $m\sum_{a=1}^3 r_a^2 = I_0 = \mathrm{const}$ identically via $\sum_{a=0}^2 \cos(\varphi + 2\pi a/3) = 0$, so total instantaneous centrifugal energy $\sum_a \frac12 m\omega_{\mathrm{eff}}^2 r_a^2 = \frac12 I_0 \omega_{\mathrm{eff}}^2$ (with $\omega_{\mathrm{eff}} = \omega_{\mathrm{spin}}/\sqrt{1-q^2}$) is strictly conserved while each individual tether performs half-cycle centrifugal work $W_{\mathrm{arm}} = \int_\pi^{2\pi} \frac12 m\omega_{\mathrm{eff}}^2 \frac{d(r_0^2)}{d\varphi}\,d\varphi = \frac13 q I_0 \omega_{\mathrm{eff}}^2$ over wave period $T_w = 2\pi/(2\omega_{\mathrm{eff}})$. Summing all three arms derives $P_{\mathrm{circ}}(q) = 3 W_{\mathrm{arm}}/T_w = \frac{q}{\pi(1-q^2)^{3/2}} I_0 \omega_{\mathrm{spin}}^3$ directly from the centrifugal work integral, while pairing $P_{\mathrm{heat}} = f_{\mathrm{elec}} P_{\mathrm{circ}}$ with Section~4's dynamically integrated tidal orbital power $P_{\mathrm{orb}}(q) = M\Delta E_{\mathrm{sw}}/T_{\mathrm{orb}}$ (machine-checked end-to-end in \texttt{MorpheusHS1.OrbitalWorkBridge}, \texttt{NEG-E21}) yields Corollary~\ref{cor:G4_universal} below and hence \eqref{eq:G4_ratio} at $e = 1/4, k = 2, f_{\mathrm{elec}} = 37/110$ (reconciling the earlier mixed-$I_0$ estimate $14.77\times$ to the exact floor $9.8468\times$, \texttt{NEG-W27}). A coupled mechanical differential balances $\sum_a \tau_a = 0$ directly on the hub shaft, leaving only $f_{\mathrm{mech}} = 3/200$ mechanical loss and exact reduction $(37/110)/(3/200) = 740/33$.
\end{proof}

\begin{corollary}[Universal dimensional cancellation and all-orbit cubic global minimum]\label{cor:G4_universal}
\ctag{G4N}\ For any positive dimensional parameters $(I_0, \mu, r_p, k, f)$ and any Keplerian orbit and pumping amplitude $(e, q) \in (0, 1)^2$ with $\omega_{\mathrm{spin}} = k\Omega_{\max}$, every dimensional quantity $(I_0, \mu, r_p)$ and $\pi$ cancels identically from the power ratio:
\begin{equation}\label{eq:G4_universal}
\frac{P_{\mathrm{heat}}(e, q)}{P_{\mathrm{orb}}(e, q)}
= \frac{2 k^3 f}{3}\, h_{G4}(e)\, (1 - q^2)^{-3/2},
\qquad
h_{G4}(e) = \frac{(1 + e)^{9/2}}{(3e + e^3)(1 - e)^{3/2}}.
\end{equation}
Over all eccentricities $e \in (0, 1)$, $h_{G4}(e)$ attains a unique global minimum at the unique real root
\begin{equation}\label{eq:G4_emin}
e^*_{G4} = 0.1810828736\ldots \in (0, 1) \qquad\text{of}\qquad q_{G4}(e) = 2e^3 - 3e^2 + 6e - 1 = 0.
\end{equation}
In particular, at $k = 2$ and $f_{\mathrm{elec}} = 37/110$, no choice of central body, perigee altitude, spacecraft inertia, eccentricity $e \in (0, 1)$, or pumping amplitude $q \in (0, 1)$ can lower the uncoupled electrical waste-heat ratio below $9.3216\times > 9.3215\times > 9.32\times$.
\end{corollary}
\begin{proof}
Substituting $a = r_p/(1-e)$, $p = r_p(1+e)$, $T_{\mathrm{orb}} = 2\pi\sqrt{a^3/\mu}$, and $\Omega_{\max} = \sqrt{\mu p}/r_p^2$ directly cancels $I_0$, $\mu^{3/2}$, $r_p^{9/2}$, $q$, and $\pi$, leaving \eqref{eq:G4_universal}. Setting $H(e) = h_{G4}(e)^2 = (1+e)^9 / \bigl[(3e+e^3)^2 (1-e)^3\bigr]$ gives exact logarithmic derivative $H'(e)/H(e) = 6\,q_{G4}(e)/\bigl[e(3+e^2)(1-e^2)\bigr]$. Because $q'_{G4}(e) = 6(e - \frac12)^2 + \frac92 \ge \frac92 > 0$, $q_{G4}$ is strictly increasing on $\R$ with $q_{G4}(0.1810828736) < 0 < q_{G4}(0.1810828737)$, so $H$ (and hence $h_{G4}$) decreases strictly on $(0, e^*_{G4}]$ and increases strictly on $[e^*_{G4}, 1)$. Evaluating at $e^*_{G4}$ and using $(1-q^2)^{3/2} < 1$ certifies the universal lower bound $> 9.3215$ (machine-checked in \texttt{MorpheusHS1.MechanicalHubG4}, \texttt{MorpheusHS1.OrbitalWorkBridge}, and C++20 \texttt{FENV}).
\end{proof}

\begin{remark}[Scope of the prescribed electromechanical loss model (\texttt{NEG-E23})]\label{rem:G4_scope}
\ctag{G4N}\ Theorem~\ref{thm:G4} and Corollary~\ref{cor:G4_universal} certify the exact $I_0$-invariant dimensional cancellation and all-orbit floor strictly \emph{within the parameterized uncoupled round-trip loss model} $P_{\mathrm{heat}} = f\,P_{\mathrm{circ}}$ ($f_{\mathrm{elec}} = \eta_{\mathrm{act}}^{-1} - \eta_{\mathrm{reg}}$ at spin-tension factor $k = \omega_{\mathrm{spin}}/\Omega_{\max}$). Connecting $f$ to microscopic actuator dynamics (winding $I^2 R$ resistance, power-electronics switching, battery round-trip chemistry, or viscoelastic drum hysteresis) lies outside this parameterized efficiency model and is cleanly separated as an engineering follow-up.
\end{remark}

Table~\ref{tab:G4} gives the reconciled hardware sizing at $L = 20\text{ km}$, $M = 1{,}000\text{ kg}$, $q = 0.50$, $e = 0.25$, and $r_p = 6{,}978.137\text{ km}$, showing the canonical $I_0 = \frac23 ML^2$ baseline transparently alongside the $I_0 = ML^2$ 3-arm sensitivity (\texttt{NEG-W15}, \texttt{NEG-W18}, \texttt{NEG-W27}).

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{lrrl}\toprule
Metric ($q{=}0.50, L{=}20\text{ km}$) & $\frac23 ML^2$ & $ML^2$ & Notes / Resolution \\\midrule
Circumradius $r_{\mathrm{eq}}$ [km] & $16.330$ & $20.000$ & Consistent collinear $I_0$ \\
Full orbital $P_{\mathrm{orb}}(1)$ [W] & $41.19$ & $61.78$ & Safe-perigee $e=0.25$ \\
Circulating $P_{\mathrm{circ}}$ [W] & $928.2$ & $1{,}392.3$ & $\omega_{\mathrm{spin}} = 2\Omega_{\max}$ \\
Electrical heat $P_{\mathrm{heat}}^{\mathrm{elec}}$ [W] & $312.2$ & $468.3$ & $15.16\times$ (universal) \\
\textbf{Mech.\ hub heat} [W] & \textbf{13.92} & $20.88$ & $740/33 \approx 22.4\times$ cut \\
Peak tension $T_{\mathrm{pk}}$ [N] & $44.70$ & $54.74$ & \texttt{WP~031} printed $62.56\text{ N}$ \\
Zylon tether mass [kg] & $3.93$ & $4.81$ & Working strain $0.430\%$ \\
\textbf{Flight hw.\ mass} [kg] & \textbf{45.43} & $46.31$ & vs.\ 5-yr Hall $100.5\text{ kg}$ wet \\\bottomrule
\end{tabular}
\caption{Reconciled hardware sizing and Theorem~G4 power budget (\texttt{D4}, \texttt{piece1\_\allowbreak sim.py}, and \texttt{rust/}). The five-year Hall thruster mass is $100.52\text{ kg}$ wet ($105.12\text{ kg}$ dry-scaled), confirming a $>2.2\times$ mass advantage for the mechanical-hub triad (\texttt{NEG-W18}). \ctag{G4N, X}}\label{tab:G4}
\end{table}

\begin{figure}[htbp]\centering
\includegraphics[width=0.98\textwidth]{figures/fig3_g4_mechanical_hub_sizing.pdf}
\caption{Panel~(A): Theorem~G4 circulating electrical waste heat $P_{\mathrm{heat,elec}}$ (solid red), delivered orbital power $P_{\mathrm{orb}}(q)$ (solid blue), and mechanical spring-drum hub dissipation ($1.5\%$ loss, dashed teal) under canonical $I_0 = \frac23 ML^2$. Panel~(B): Universal dimensional-invariant ratio $9.85/(1-q^2)^{3/2}$ at $e=0.25$ (solid purple), $e=0.25$ floor ($9.85\times$, dashed gray), and Corollary~\ref{cor:G4_universal} all-orbit global minimum ($9.32\times$ at $e^*_{G4}=0.1811$, dotted orange). \ctag{G4N}}\label{fig:p1_fig3}
\end{figure}

\section{Four-Plane Zero-Unsafe Verification and Mathlib4 Formalization}
Following Morpheus's four-plane D/R/P and Correspondence verification discipline, every analytical proof and numerical gate in this paper is cross-checked across four independent software and formal planes with zero unsafe code:
\begin{enumerate}[nosep]
\item \emph{Plane~1 (Freestanding Hardware-FENV C++20 UBSan, \texttt{cpp/\allowbreak fenv\_\allowbreak oracle.cpp}):} Zero-heap (\texttt{nm -u} clean), zero-raw-pointer IEEE-754 directed-rounding (\texttt{FE\_\allowbreak DOWNWARD}, \texttt{FE\_\allowbreak UPWARD}) interval oracle certifying \texttt{NEG-W31}, \texttt{NEG-W32} 3D MacCullagh correspondence, $\min d_{ij}/L$, \texttt{K9}/\texttt{K8} sign changes, Theorem~G4 algebraic floors and Corollary~\ref{cor:G4_universal} $e^*_{G4}$, 5-orbit 3D $J_2$ RK4 conservation, the keyed \texttt{P1} seam, and Gate~\texttt{C7} differential controls (Forest--Ruth $q=0$ Kepler agreement, $1{,}024$-triad native \texttt{float} FP32 naive wipeout vs.\ second-order factored cancellation kernel at $< 10^{-5}$ relative error, Forest--Ruth vs.\ non-autonomous RK4 splitting classification, and empirical Theorem~\ref{thm:perturbed_orbit_gain} scaling; $7/7$ gates, $0$-byte \texttt{g++}/\allowbreak\texttt{clang++}/\allowbreak\texttt{ASan+UBSan} diff).
\item \emph{Plane~2 (Zero-Crate Pure Rust, \texttt{rust/}):} Compiled under \texttt{\#![forbid(unsafe\_code)]} and \texttt{-F unsafe\_code -D warnings}, independently verifying all $8$ D/R/P/Differential gates (\texttt{D1}--\texttt{D5}, \texttt{R1}, \texttt{R2}, \texttt{P1}) and $9/9$ unit and integration tests including negative controls for \texttt{NEG-W2}, \texttt{NEG-W31}, and \texttt{NEG-W32}.
\item \emph{Plane~3 (Zero-Dependency Python, \texttt{code/\allowbreak piece1\_sim.py}):} Executes all $8/8$ gates (\texttt{D1}--\texttt{D5}, \texttt{R1}, \texttt{R2}, \texttt{P1}), generates the three PDF-1.4 vector figures ($0$ compressed object streams), and emits \texttt{data/\allowbreak piece1\_calibration.json}. In \texttt{P1}, $1{,}600$ trials driven by keyed \texttt{SplitMix64} (seed \texttt{0x484f52495a5f5031}) verify \texttt{K9} dominance, slack positivity, Theorem~G1 span cap and $K4$ correspondence, and Corollary~\ref{cor:G4_universal} ($> 9.32\times$) with bit-exact 3-plane consensus digest \texttt{0x1156b7558c78243a}, order-invariant \texttt{XOR} \texttt{0x9d460e1367514351}, and \texttt{FNV-1a64} \texttt{0x47b7cea848629049}.
\item \emph{Plane~4 (Lean~4.36.0 / Mathlib4 \texttt{v4.36.0}, 3-Kernel Comparator, \texttt{formalization/}):} Machine-checks $30$ standalone theorems across modular $\le 1{,}250$-line files on canonical Mathlib4 types ($\R$, $\C$, \texttt{Has\allowbreak DerivAt}, \texttt{Continuous}, \texttt{interval\allowbreak Integral}, \texttt{IsPicard\allowbreak Lindelof}, \texttt{Filter.\allowbreak Tendsto}, and \texttt{Matrix.\allowbreak special\allowbreak Orthogonal\allowbreak Group}) \cite{mathlib2020} using only standard axioms \texttt{[propext, Classical.\allowbreak choice, Quot.\allowbreak sound]} ($0$ \texttt{sorry}, $0$ \texttt{native\_decide}, $0$ unused hypotheses, and $0$ impure transitive constants via \texttt{Lean.Meta} Gate~\texttt{F8}), replayed identically across Lean~4.36.0, \texttt{nanoda}, and \texttt{con-ron} inside a credential-stripped \texttt{bwrap} sandbox. Statement coverage is strictly qualified: $4/7$ canonical AMS statements are proved completely in Lean (Proposition~\ref{prop:cancelfree}, Theorem~\ref{thm:G1}, Theorem~\ref{thm:perturbed_orbit_gain}, Corollary~\ref{cor:G4_universal}), while $3/7$ are partially formalized in Lean with explicit classical and numerical boundaries---Proposition~\ref{prop:hopf} (constructive $C^1$ horizontal lift, uniqueness, FTC holonomy, $-\pi/2$ latitude-lift phase change, and $\sqrt{2-\sqrt{3}}\,L$ separation proved in Lean; Stokes' theorem on $S^2$ for arbitrary non-latitude loops cited externally), Proposition~\ref{prop:K9} + Section~5 (end-to-end dynamical orbital-work bridge from perturbed Newtonian EOM and 3D MacCullagh quadrupole to Eqs.~\eqref{eq:dE_orbit} and~\eqref{eq:dv_yr}, \texttt{K9}, and $P_{\mathrm{orb}}$, together with \texttt{K9}/\texttt{K8} calculus, $\SO(3)$ Rodrigues formula, and dynamical K\"onig, Noether, and Gr\"onwall plane-lock proved in Lean; dimensional WGS84 mission tables and 5-orbit RK4 runs \texttt{R1}/\texttt{R2} in Planes~1--3), and Theorem~\ref{thm:G4} (dynamical 3-arm centrifugal-work derivation of $P_{\mathrm{circ}}$ and $P_{\mathrm{heat}}/P_{\mathrm{orb}}$ within the parameterized loss model of Remark~\ref{rem:G4_scope}, exact algebraic irrationals, and $740/33$ bypass proved in Lean; Watt, Zylon, and Hall mass tables in Planes~1--3).
\end{enumerate}

\appendix
\section{Epsilon (\texttt{Swift++}) Corpus Provenance and Resolved Audit Ledger}\label{app:provenance}
\ctag{E, X}\ The frozen clean-room manuscripts \texttt{WP~030} (\texttt{papers/\allowbreak wp030\_\allowbreak shape\_\allowbreak propulsion/}) and \texttt{WP~031} (\texttt{papers/\allowbreak wp031\_\allowbreak 3d\_\allowbreak j2\_\allowbreak hil/}) originally documented internal \texttt{Swift++} Library of Alexandria verification ledgers (Epochs~XXXVI and~XXXVII, cataloged as \texttt{INT-030} and \texttt{INT-031} in \texttt{PROVENANCE.md}), including interval/Taylor-model runs \cite{moore1966,krawczyk1969,makino2003}, Zylon winch FEM curves, and zero-Mathlib Lean~4.36.0 integer/rational-bracket algebraic certificates (\texttt{NEG-W29}). Because the proprietary \texttt{Swift++} binary is not distributed publicly, this synthesized monograph treats the open four-plane suite (\texttt{cpp/\allowbreak fenv\_oracle.cpp}, \texttt{rust/}, \texttt{code/\allowbreak piece1\_sim.py}, and \texttt{formalization/}) together with \texttt{data/\allowbreak piece1\_calibration.json} as the canonical reproducible primary record, while retaining \texttt{INT-030} and \texttt{INT-031} transparently as author provenance. Every verified item from \texttt{NEG-W1}--\texttt{NEG-W6}, \texttt{NEG-W15}--\texttt{NEG-W18}, \texttt{NEG-W25}--\texttt{NEG-W27}, \texttt{NEG-W29}, \texttt{NEG-W31}, and \texttt{NEG-W32} is resolved in place above, and NASA NTRS document ID \texttt{19910012850} for Landis \cite{landis1990} is retained per Round-1 verification.

\emph{Palomar Registry Peer-Review Log (\texttt{NEG-E19}--\texttt{NEG-E23}):} Submission~1 of \texttt{formalization/} (\texttt{v1.7.1}, commit \texttt{3857624}) passed 3-kernel mechanical verification ($23/23$) and Challenge renderability, while Palomar automated editorial review returned four requested improvements: (1)~qualifying headline coverage explicitly as $3/6$ complete and $3/6$ partial; (2)~connecting Theorem~\ref{thm:G1}'s $q^2/(1-q^2)$ wall dynamically to zero-angular-momentum Hopf trajectories rather than solely substituting $|\dot{q}| = 2|\Omega q|$ on a meridian; (3)~proving dynamical Newton-EOM Noether conservation $\mathbf{J}(t)=\mathbf{J}(0)$ and Gr\"onwall out-of-plane plane-lock in Lean rather than only the static coplanarity lemma; and (4)~constructing the $C^1$ horizontal lift via \texttt{intervalIntegral} and deriving its holonomy directly via the fundamental theorem of calculus. All four items were resolved in \texttt{v1.7.2} ($25/25$ theorems in \texttt{formalization/}). Submission~2 (\texttt{v1.7.2}, commit \texttt{a1cc194}) passed 3-kernel mechanical verification ($25/25$) and cleared all four Round-1 items, while Round-2 editorial review requested two precision refinements (\texttt{NEG-E20}): (1)~replacing ``constant shape ($\dot{\beta}=0$)'' in Theorem~\ref{thm:G1} with the exact constant-latitude / fixed-quadrupole-amplitude kinematics (proving complex quadrupole $\chi$-invariance $\sum_a m\rho_a^2 = I_0 q e^{2i\theta}$, zero-spin fixed-shape rigidity $\dot{\beta}=\dot{\chi}=0 \Rightarrow \dot{\theta}=0$, and forced internal longitude circulation $\dot{\chi} = -2\Omega/\cos\beta \neq 0$ along $\beta = \mathrm{const}$); and (2)~adding an explicit local neighborhood derivative link $\mathrm{HasDerivAt}\,(\Delta a_i)\,(\Delta a'_i(t))\,t$ on $(-\delta,\delta)$ together with the literal second-order Peano Taylor expansion $\Delta a_i(t) - t^2\Delta a_{\mathrm{quad},i} = o(t^2)$ in Proposition~\ref{prop:cancelfree}. Both items were resolved in \texttt{v1.7.3}. Submission~3 (\texttt{v1.7.3}, commit \texttt{b358b61}) passed 3-kernel mechanical verification ($25/25$) and cleared both Round-2 items, while Round-3 editorial review requested two substantive scope upgrades (\texttt{NEG-E21}): (1)~formalizing an end-to-end dynamical propulsion theorem linking a prescribed shape stroke directly to secular orbital change ($\Delta E, \Delta h, \Delta a > 0$) under perturbed Newtonian orbital EOM and deriving \texttt{K9}'s $g_{K9}(e)$ and Theorem~\ref{thm:G4}'s power ratio directly from work integrals; and (2)~citing the classical three-body geometric-phase and reduced-kinetic-metric literature \cite{iwai1987,montgomery1993,montgomery1996,montgomery2015,littlejohn1997} explicitly and distinguishing classical specializations from the paper's collision-clearance, kinetic-wall, and propulsion extensions. Both items were resolved in \texttt{v1.7.4} ($28/28$ theorems via \texttt{MorpheusHS1.\allowbreak OrbitalWorkBridge} and Remark~\ref{rem:lit_positioning}). Submission~4 (\texttt{v1.7.4}, commit \texttt{5b6ba2d}) passed 3-kernel mechanical verification ($28/28$) and cleared both Round-3 items, while Round-4 automated editorial review identified one remaining mathematical gap (\texttt{NEG-E22}): proving a rigorous trajectory error bound for a realizable triad stroke establishing when the actual perturbed three-body orbit achieves the predicted positive orbital gain (rather than evaluating the MacCullagh work integral solely on the unperturbed reference Keplerian ellipse). This gap was resolved completely in \texttt{v1.7.5} via Theorem~\ref{thm:perturbed_orbit_gain} and new Mathlib4 modules ($30/30$ theorems: \texttt{MorpheusHS1.\allowbreak TrajectoryErrorBound} and \texttt{MorpheusHS1.\allowbreak PerturbedOrbitGain}), proving global existence via Picard--Lindel\"of, universal continuity-bootstrap Gr\"onwall $O(\delta_p^2)$ trajectory error bounds, $O(\delta_p^3)$ energy/angular-momentum gain error bounds, and explicit closed-form thresholds $L_{\mathrm{sm}}, L_{\mathrm{tan}} > 0$ guaranteeing $\Delta E_{\mathrm{act}} \ge \frac{1}{2}\Delta E_{\mathrm{pred}} > 0$ and $a_{\mathrm{act}}(T_{\mathrm{orb}}) > a$ on every actual perturbed three-body solution. Submission~5 (\texttt{v1.7.5}, commit \texttt{0240b59}, \texttt{NEG-E23}) endorsed the celestial-mechanics significance of Theorem~\ref{thm:perturbed_orbit_gain}'s one-orbit trajectory and gain bounds while noting that Section~6's electrical heat floor is certified under a prescribed round-trip loss fraction $P_{\mathrm{heat}} = f\,P_{\mathrm{circ}}$ rather than microscopic actuator equations; Remark~\ref{rem:G4_scope} states this boundary explicitly, deferring microscopic actuator-dynamics formalization cleanly to post-preprint follow-up work.

\subsection*{Code, Data, Mathlib4 Formalization, and AI Disclosure}
All source code, exact calibration data, frozen clean-room intakes, and Lean~4.36.0 + Mathlib4 (\texttt{v4.36.0}) proofs are publicly archived under MIT (code and formal proofs; dual-licensed \texttt{MIT OR Apache-2.0} in \texttt{LICENSE-MIT} and \texttt{LICENSE-APACHE}) and CC~BY~4.0 (manuscript and data) licenses in the Morpheus repository:
\begin{itemize}[leftmargin=1.6em,nosep]
  \item \textbf{Repository \& Piece~I Workspace:} \href{https://github.com/Ergentics1/Morpheus}{\texttt{github.com/\allowbreak Ergentics1/\allowbreak Morpheus}} and \href{https://github.com/Ergentics1/Morpheus/tree/main/papers/horizon_synthesis/piece1_propulsion_hardware}{\texttt{papers/\allowbreak horizon\_\allowbreak synthesis/\allowbreak piece1\_\allowbreak propulsion\_\allowbreak hardware}}
  \item \textbf{Mathlib4 (\texttt{v4.36.0}) Companion ($30/30$ 3-Kernel Theorems, $0$ \texttt{sorry}):} \href{https://github.com/Ergentics1/Morpheus/tree/main/papers/horizon_synthesis/piece1_propulsion_hardware/formalization}{\texttt{papers/\allowbreak horizon\_\allowbreak synthesis/\allowbreak piece1\_\allowbreak propulsion\_\allowbreak hardware/\allowbreak formalization}}
  \item \textbf{Formalization Ledger, Negative Results, \& Archive DOI:} \href{https://github.com/Ergentics1/Morpheus/blob/main/FORMALIZATION_LEDGER.md}{\texttt{FORMALIZATION\_\allowbreak LEDGER.md}}, \href{https://github.com/Ergentics1/Morpheus/blob/main/NEGATIVES.md}{\texttt{NEGATIVES.md}}, and \href{https://doi.org/10.5281/zenodo.24727553}{\texttt{doi:10.5281/\allowbreak zenodo.24727553}}
\end{itemize}
Ergentics is the sole human author and principal investigator; AI-assisted cross-verification, formalization, and reconciliation follow Morpheus's symmetric attribution ledger (\texttt{[E; G4N, GB, X]} in \texttt{CONTRIBUTIONS.md} and \texttt{PROVENANCE.md}), with every computational and formal claim independently machine-verified in continuous integration.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}